\documentclass[11pt,reqno]{amsart}
\usepackage{amsmath,amsfonts, amssymb, amsthm}
  \usepackage{paralist}
  \usepackage{graphics} 
  \usepackage{epsfig} 
\usepackage{graphicx}  \usepackage{epstopdf}
 \usepackage[colorlinks=true]{hyperref}
\hypersetup{urlcolor=blue, citecolor=red}

\newtheorem{theorem}{Theorem}[section]

\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}{Proposition}
\newtheorem{conjecture}{Conjecture}[section]

\theoremstyle{definition}

\newtheorem{remark}{Remark}[section]

\def\Z{\mathbb Z}
\def\N{\mathbb N}

\def\F{\mathbb F}
\def\l{\left}
\def\r{\right}
\def\bg{\bigg}
\def\({\bg(}
\def\){\bg)}
\def\t{\text}
\def\f{\frac}

\def\lcm{\rm{lcm}}
\def\ord{{\rm ord}}

\def\ls{\leq}
\def\gs{\geq}
\def\se {\subseteq}
\def\sm{\setminus}

\def\al{\alpha}

\def\ra{\rightarrow}

\def\colon{{:}\;}

\begin{document}
\hbox{Preprint}
\medskip

\title[On covers of groups by cosets]{On combinatorial properties of \\ covers of groups by cosets}
\author[Zhi-Wei Sun]{Zhi-Wei Sun}
\hypersetup{pdftitle={On combinatorial properties of covers of groups by cosets},pdfauthor={Zhi-Wei Sun}}

\address{School of Mathematics, Nanjing
University, Nanjing 210093, People's Republic of China}
\email{zwsun@nju.edu.cn}


\begin{abstract}
Let $A=\{a_iG_i\}_{i=1}^k$ be a finite system of left cosets
in a group $G$ such that the quotient of $G$ by the core of each
$G_i$ is solvable. We prove that if $A$ covers every element of
$G$ exactly $m$ times, then $k\ge m+f(N)$, where $N$ is
the least common multiple of the subgroup indices and
$f(N)=\sum_{p\mid N}\mathrm{ord}_p(N)(p-1)$ with $p$ prime.
This confirms a previous conjecture of the author.
We also give counterexamples to a conjecture on minimal covers
by subnormal subgroups and to a proposed extension of
M.-Z. Zhang's theorem on covers of the integers.
For each odd prime $p$, we construct a cover of $C_2^2\times C_p^2$
by cosets for which no nonempty subsystem has an integral sum of
reciprocals of the subgroup indices.
Finally, we discuss recent counterexamples to a conjecture
on pairwise disjoint cosets, and propose a corrected version for subnormal
subgroups.
\end{abstract}
\maketitle

\section{Introduction}
\setcounter{equation}{0}

Let $G$ be a group with identity $e$, and let
\begin{equation}\label{system}
A=\{a_iG_i\}_{i=1}^k
\end{equation}
be a finite system of left cosets of subgroups $G_1,\ldots,G_k$ of $G$
(with repetitions allowed). The covering function of $A$ is
$$w_A(x)=|\{i\in\{1,\ldots,k\}:\ x\in a_iG_i\}|\quad(x\in G).$$
For $m\in\Z^+=\{1,2,\ldots\}$, we call $A$ an
{\it $m$-cover} of $G$ if $w_A(x)\gs m$ for every $x\in G$.
An $m$-cover $A$ is said to be {\it minimal} if no proper subsystem
of $A$ is an $m$-cover of $G$, and {\it exact} if $w_A(x)=m$
for every $x\in G$.

By a fundamental result of B. H. Neumann \cite{N54a,N54b} (see also, M. J. Tomkinson \cite{Tom}),
the members of any finite $1$-cover whose subgroups have finite
index already cover the group. The same theorem implies that
all subgroups occurring in a finite minimal $m$-cover have
finite index: for each $i$, there is a point $x\in a_iG_i$
with $w_A(x)=m$, since removal of the $i$th member destroys
the $m$-cover property. Deleting the other $m-1$ members
containing $x$ leaves a $1$-cover in which $x$ belongs only
to the $i$th member. By Neumann's theorem, $[G:G_i]<\infty$.
In particular, since any exact $m$-cover is minimal, all
its subgroup indices are finite.

We recall the Mycielski function $f\colon\Z^+\ra\N=\{0,1,\ldots\}$ 
given by
\begin{equation}\label{myc}
f(n)=\sum_{p\mid n}\ord_p(n)(p-1)\quad(n\in\Z^+),
\end{equation}
where the sum is over primes $p$ dividing $n$ and
$\ord_p(n)=\max\{a\in\N:\ p^a\mid n\}$ is the $p$-adic
valuation of $n$.
In particular, $f(1)=0$ and $f(ab)=f(a)+f(b)$ for all $a,b\in\Z^+$.

The Mycielski--Sierpi\'nski conjecture on disjoint covers of abelian groups and
Zn\'am's conjecture on disjoint covers of the integers motivated
a number of results on the relation between the number of cosets
and the indices of the subgroups involved.
In 1974 Korec \cite{K74} showed that if \eqref{system}
is a disjoint cover of $G$ with each $G_i$ normal in $G$, then
$$k\gs1+f\bigg(\bigg[G:\bigcap_{i=1}^k G_i\bigg]\bigg).$$
In 2001 the author \cite[Theorem 4.2]{S01} obtained for an exact
$m$-cover with all the $G_i$ subnormal in $G$ the stronger bound
\begin{equation}\label{subnormal}
k\gs m+d\bigg(G,\bigcap_{i=1}^k G_i\bigg)
\gs m+f\bigg(\bigg[G:\bigcap_{i=1}^k G_i\bigg]\bigg),
\end{equation}
where, for a finite-index subnormal subgroup $H$ of $G$,
$d(G,H)$ is the sum of the numbers $[H_j:H_{j-1}]-1$ along
a composition series $H=H_0\lhd H_1\lhd\cdots\lhd H_s=G$
from $H$ to $G$ (see also \cite[Theorem 1.2]{LS08}).
Here $H_{j-1}\lhd H_j$ means normality, and the factors in
a composition series are simple and nontrivial. The value
of $d(G,H)$ is independent of the choice of composition series
by the Jordan--H\"older theorem.
For an exact $m$-cover without the subnormality assumption,
the author \cite[Theorem 4.1 and Remark 4.1]{S01} proved that
$k\gs m+f([G:G_i])$ whenever $G/(G_i)_G$ is solvable. 
(Recall that the core of a subgroup $H$ in $G$ is
$H_G=\bigcap_{g\in G}gHg^{-1}$.)

On p.~418 of \cite{S01} the author conjectured a strengthening
of this bound in terms of the least common multiple of the indices.
We confirm the conjecture in this paper.

\begin{theorem}\label{th-main}
Let $A=\{a_iG_i\}_{i=1}^k$ be an exact $m$-cover of a group $G$
such that $G/(G_i)_G$ is solvable for each $i\in\{1,\ldots,k\}$.
Then
\begin{equation}\label{mainineq}
k\gs m+f(N),\quad\text{where}\quad
N=\lcm_{1\ls i\ls k}[G:G_i].
\end{equation}
\end{theorem}

As each $[G:G_i]$ is finite, the quotient of $G$ by
$\bigcap_{i=1}^k(G_i)_G$ is a finite solvable group. Thus the
essential case of Theorem \ref{th-main} is that of a finite
solvable group, with arbitrary subgroups $G_i$.

For covers that are not exact, quite different phenomena occur.
In 2008 G. Lettl and the author \cite[Theorem 1.3]{LS08}
proved for an $m$-cover \eqref{system} of an abelian group $G$
and any $a\in G$ with $w_A(a)=m$ that
$$k\gs m+f\bigg(\bigg[G:\bigcap_{\substack{1\ls i\ls k\\
a\in a_iG_i}}G_i\bigg]\bigg).$$
In particular, $k\gs m+f([G:G_i])$ for each $i$ if $A$ is minimal.
As noted in \cite[Example 1.1]{LS08}, the intersection of all the
$G_i$ cannot in general be used in this bound: the $p+1$
subgroups of order $p$ in the elementary abelian group of
order $p^2$ form a minimal $1$-cover with trivial intersection.
In Section 3 we show that even a weaker bound on the index of
the intersection conjectured in \cite{S06} is false. We also
discuss two other conjectures on cosets of groups.

\section{Proof of the main theorem}
\setcounter{equation}{0}

Throughout the first part of this section, $G$ is a finite
solvable group, and
\begin{equation}\label{series}
G=L_0\rhd L_1\rhd\cdots\rhd L_d=\{e\}
\end{equation}
is a composition series of $G$, with
$p_j=[L_{j-1}:L_j]$ prime for $j=1,\ldots,d$.
Let $C_i=a_iG_i$ ($1\ls i\ls k$) be arbitrary left cosets
in $G$; at this point we do not assume that they cover $G$.
For each $i$ put
\begin{equation}\label{Si}
S_i=\{j\in\{1,\ldots,d\}:\ G_i\cap L_{j-1}\se L_j\}.
\end{equation}
Since $L_j\lhd L_{j-1}$ and $[L_{j-1}:L_j]=p_j$,
the natural homomorphism from $G_i\cap L_{j-1}$ to
$L_{j-1}/L_j$ has kernel $G_i\cap L_j$. Consequently,
\begin{equation}\label{indexproduct}
[G:G_i]=\prod_{j\in S_i}p_j.
\end{equation}

The left cosets of each $L_{j-1}$ are partitioned into
$p_j$ left cosets of $L_j$.
For a left coset $V$ of $L_{j-1}$ meeting $C_i$, choose
$x\in C_i\cap V$. Then $C_i\cap V=x(G_i\cap L_{j-1})$.
If $j\in S_i$, this intersection lies in just one of the
$L_j$-cosets in $V$. If $j\notin S_i$, it meets all $p_j$
such cosets, in each of them in exactly $|G_i\cap L_j|$
elements. This follows from the homomorphism just used in
proving \eqref{indexproduct}.
If $C_i$ misses $V$, of course it misses all its subcosets.

For $I\se\{1,\ldots,k\}$ and any nonempty subset $V$ of $G$,
write
$$\rho_I(V)=\sum_{i\in I}\f{|C_i\cap V|}{|V|}.$$
This is the average of the covering function of the subsystem
with indices in $I$ over $V$.
Let $B$ be a left coset of $L_r$ ($0\ls r\ls d$).
We say that a level $j$ ($r<j\ls d$) is {\it balanced} for
$I$ in $B$ if, for every left coset $V\se B$ of $L_{j-1}$,
the values of $\rho_I(U)$ on the $p_j$ left cosets $U$ of $L_j$
contained in $V$ are equal.

\begin{lemma}\label{lem-balance}
Let $B$ be a left coset of $L_r$, and let
$I\se\{1,\ldots,k\}$ with each $C_i$ ($i\in I$) meeting $B$.
Let $J\se\{r+1,\ldots,d\}$. Suppose that every $j\in J$
is balanced for $I$ in $B$ and belongs to $S_i$ for some $i\in I$.
Then, for every $x\in B$, we have
\begin{equation}\label{balanceineq}
|I|\gs |\{i\in I:\ x\in C_i\}|+\sum_{j\in J}(p_j-1).
\end{equation}
\end{lemma}

\begin{proof}
We use induction on $d-r$. If $r=d$, the assertion is
immediate since $J=\emptyset$.

Now let $r<d$ and fix $x\in B$. For $r\ls t\ls d$ put
$B_t=xL_t$; thus $B_r=B$ and $B_d=\{x\}$.
For each $t=r+1,\ldots,d$ and each left coset $U$ of $L_t$
with $U\se B_{t-1}$ and $U\ne B_t$, put
\begin{equation}\label{IU}
I_U=\{i\in I:\ C_i\cap U\ne\emptyset,\ C_i\cap B_t=\emptyset\}.
\end{equation}
In what follows, $U$ ranges over these off-branch cosets,
which are pairwise disjoint. The nonempty sets $I_U$ form
a partition of $I\sm\{i\in I:\ x\in C_i\}$.
In fact, if $i\in I$ and $x\notin C_i$, there is a
unique first level $t>r$ at which $C_i$ misses $B_t$.
As $C_i$ meets $B_{t-1}$ but misses one of its $L_t$-cosets,
we must have $t\in S_i$, and $C_i$ meets exactly one of
the other $L_t$-cosets in $B_{t-1}$. This puts $i$ in exactly
one of the sets \eqref{IU}.

Let $b$ denote the number of the nonempty sets $I_U$.
Divide $J$ into the two disjoint sets
\begin{align*}
J_1=\{j\in J:\ j\in S_i\ \text{and}\ C_i\cap B_{j-1}
\ne\emptyset\ \text{for some}\ i\in I\}\ \t{and}\ J_2=J\sm J_1.
\end{align*}
For $j\in J_1$, consider the subdivision of $B_{j-1}$
into its $p_j$ left cosets of $L_j$.
Each $i\in I$ with $j\notin S_i$ contributes equally to
$\rho_I$ on these cosets. By the balance condition for $j$,
the sum of the contributions from the remaining indices
($i\in I$ with $j\in S_i$) is therefore constant on the
$p_j$ cosets, and is positive since $j\in J_1$.
Each of the $p_j-1$ cosets other than $B_j$ must meet at least
one $C_i$ with $j\in S_i$. Such a $C_i$ misses $B_j$, and
hence the corresponding $I_U$ is nonempty.
As the off-branch cosets obtained at different levels
are distinct, we have
\begin{equation}\label{b-bound}
b\gs\sum_{j\in J_1}(p_j-1).
\end{equation}

We next assign each $j\in J_2$ to one of the nonempty sets
$I_U$ in such a way that the induction hypothesis can be
applied within $U$. For $j\in J_2$, let $t$ be the greatest
integer in $\{r,\ldots,j-1\}$ for which some $i\in I$
satisfies $j\in S_i$ and $C_i\cap B_t\ne\emptyset$.
Such a $t$ exists because every $C_i$ with $i\in I$ meets $B$
and $j$ belongs to some $S_i$ ($i\in I$).
Also $t<j-1$ by the definition of $J_2$.
Choose such an $i$ for this $t$. Then $C_i$ misses $B_{t+1}$,
so $i\in I_U$ for a unique left coset $U$ of $L_{t+1}$
in $B_t$ other than $B_{t+1}$. Assign $j$ to this $U$.

We verify that $j$ is balanced for $I_U$ in $U$.
If $h\in I\sm I_U$ and $C_h\cap U\ne\emptyset$, then
$C_h\cap B_{t+1}\ne\emptyset$ by \eqref{IU}.
By the maximal choice of $t$, this implies $j\notin S_h$.
Thus the contribution of $C_h$ to the average over each
$L_j$-coset in any $L_{j-1}$-coset contained in $U$ is
constant within that $L_{j-1}$-coset.
The same holds (with contribution zero) if $C_h$ misses $U$.
Subtracting these contributions from the balance condition
for $I$ proves that $j$ is balanced for $I_U$ in $U$.
Furthermore, $j>t+1$ and $j\in S_i$ for the chosen $i\in I_U$.

For each $U$ with $I_U\ne\emptyset$, let $J_U$ be the set
of all levels assigned to $U$ in this way. All cosets with
indices in $I_U$ meet $U$, and the preceding argument verifies
the other hypotheses of the lemma for $U$, $I_U$ and $J_U$.
Since $U$ lies at a level strictly greater than $r$, the
induction hypothesis applies. Choosing a point of $U$
in at least one of the $C_i$ ($i\in I_U$), we get
$$|I_U|\gs 1+\sum_{j\in J_U}(p_j-1).$$
This inequality also holds if $J_U=\emptyset$.

Summing over all $U$ with $I_U\ne\emptyset$ and using the
partition of the indices, the partition of $J_2$ by the
sets $J_U$, and \eqref{b-bound}, we obtain
\begin{align*}
|I|-|\{i\in I:\ x\in C_i\}|
&=\sum_{U:\ I_U\ne\emptyset}|I_U|\\
&\gs b+\sum_{j\in J_2}(p_j-1)\\
&\gs\sum_{j\in J}(p_j-1).
\end{align*}
This completes the induction.
\end{proof}

\begin{proof}[Proof of Theorem \ref{th-main}]
First assume that $G$ is finite and solvable, and use the
notation in \eqref{series}--\eqref{Si}.
Put $I=\{1,\ldots,k\}$ and $J=\bigcup_{i=1}^k S_i$.
Since $A$ is an exact $m$-cover, $\rho_I(V)=m$ for every
nonempty subset $V$ of $G$. Hence all levels are balanced
for $I$ in $G$. Applying Lemma \ref{lem-balance} to $B=G$
and any $x\in G$, we get
\begin{equation}\label{strongbound}
k\gs m+\sum_{j\in\bigcup_{i=1}^k S_i}(p_j-1).
\end{equation}
For each prime $p$, by \eqref{indexproduct} we have
\begin{align*}
\ord_p(N)&=\max_{1\ls i\ls k}\ord_p([G:G_i])\\
&=\max_{1\ls i\ls k}|\{j\in S_i:\ p_j=p\}|\\
&\ls|\{j\in J:\ p_j=p\}|.
\end{align*}
Multiplying by $p-1$ and summing over the primes $p$ dividing
$|G|$, we infer from \eqref{strongbound} that
$k-m\gs f(N)$ as desired.

For a general group $G$ under the hypotheses of the theorem,
each $G_i$ has finite index by Neumann's result as explained
in Section 1. Set $K=\bigcap_{i=1}^k(G_i)_G$.
Each $(G_i)_G$ is a finite-index normal subgroup (as the kernel
of the permutation action on the left cosets of $G_i$).
Thus $K$ is a finite-index normal subgroup of $G$ and
$G/K$ embeds in $\prod_{i=1}^kG/(G_i)_G$.
Since finite direct products and subgroups of solvable
groups are solvable, $G/K$ is finite and solvable.
As $K\se G_i$ for every $i$, the system
$$\{(a_iK)(G_i/K)\}_{i=1}^k$$
is an exact $m$-cover of $G/K$, with
$[G/K:G_i/K]=[G:G_i]$.
The finite solvable case now yields \eqref{mainineq}.
\end{proof}

\begin{remark}
Inequality \eqref{strongbound} holds for every composition
series of a finite solvable group. It may be stronger than
\eqref{mainineq}, since different subgroups can contribute
different occurrences of the same prime in the composition
series, even when their indices are equal. For example,
in the additive group $G=\F_2^2$, take all cosets of each of
two distinct subgroups of order two. This is an exact $2$-cover
by four cosets. For a composition series passing through one
of these subgroups, the union of the $S_i$ contains both levels,
so \eqref{strongbound} gives the sharp bound $k\gs4$ while
\eqref{mainineq} only gives $k\gs3$.
\end{remark}

\begin{remark}
The lower bound in Theorem \ref{th-main} is best possible
for every $m,N\in\Z^+$. Take a cyclic group $G$ of order $N$ with
a composition series as in \eqref{series}.
For each $j$ take the $p_j-1$ left cosets of $L_j$ in
$L_{j-1}$ other than $L_j$. Together with the singleton
$\{e\}$ they partition $G$. Add $m-1$ copies of $G$ to obtain
an exact $m$-cover. The least common multiple of the subgroup
indices is $N$ (one coset is a singleton), and the number of
cosets is
$$m+\sum_{j=1}^d(p_j-1)=m+f(N).$$
This is the usual construction along a series of subgroups
(cf. \cite[Example 1.2]{S01}).
\end{remark}

\section{Counterexamples to some conjectures}
\setcounter{equation}{0}

\subsection{On minimal covers of groups by subnormal subgroups}

In 2004, Guo and Sun made the following conjecture
(cf. \cite[Conjecture 1.1]{S06}): Suppose that
$\{G_i\}_{i=1}^k$ is a minimal $m$-cover of a group $G$
by subnormal subgroups with
$$\bigg[G:\bigcap_{i=1}^kG_i\bigg]=\prod_{t=1}^r p_t^{\al_t},$$
where the $p_t$ are distinct primes and the $\al_t$ are
positive integers. Then
\begin{equation}\label{GS}
k>m+\sum_{t=1}^r(\al_t-1)(p_t-1).
\end{equation}
The following result shows that the conjecture is false even
for an elementary abelian group of rank three.

\begin{theorem}\label{th-GS}
For any prime $p\gs5$, the additive group $\F_p^3$ admits a
minimal $1$-cover by $3(p+1)/2$ subgroups of index $p$
whose intersection is $\{0\}$.
\end{theorem}

\begin{proof}
Let $\F_p=\Z/p\Z$ and let $\chi$ be the quadratic character of
$\F_p$, with $\chi(0)=0$. Put $h(x)=x\chi(x)$ for $x\in\F_p$.
Let
$$D=\bigg\{\f{h(x)-h(y)}{x-y}:\ x,y\in\F_p,\ x\ne y\bigg\}.$$
We claim that
\begin{equation}\label{directions}
D=\{1,-1\}\cup\bigg\{\f{1+t}{1-t}:\
t\in\F_p^\times,\ \chi(t)=-1\bigg\}.
\end{equation}
In fact, if one of $x,y$ is zero, or if both are nonzero
with the same character, the slope is $1$ or $-1$.
Both values occur. Otherwise, interchanging $x$ and $y$
if necessary, we have $\chi(x)=1$ and $\chi(y)=-1$,
and the slope is $(1+t)/(1-t)$ with $t=y/x$ a nonsquare.
Conversely, taking $x=1$ and $y=t$ yields every such slope.
The map $t\mapsto(1+t)/(1-t)$ is injective on the nonsquares
and takes neither of the values $1,-1$ (as $p$ is odd).
Thus \eqref{directions} gives $|D|=(p+3)/2$.

Consider the following two families of subgroups of the
additive group $G=\F_p^3$:
\begin{align*}
H_x&=\{(u,v,w)\in G:\ xu+h(x)v+w=0\}\quad(x\in\F_p),\\
K_s&=\{(u,v,w)\in G:\ u+sv=0\}\quad(s\in D).
\end{align*}
These are $p+|D|$ distinct hyperplanes of index $p$: each
is the kernel of a nonzero linear form, and no two of the
displayed forms are proportional.

For any $(u,v,w)\in G$ outside all $K_s$ ($s\in D$),
the map $x\mapsto ux+vh(x)$ on $\F_p$ is injective,
since a collision for distinct $x,y$ would yield
$u+v(h(x)-h(y))/(x-y)=0$. Hence it is surjective, and
$ux+vh(x)=-w$ for some $x\in\F_p$. Thus the displayed
subgroups cover $G$.

To verify minimality, observe that $(1,0,-x)$ belongs to
$H_x$ and to no other displayed subgroup. For each $s\in D$,
the map $x\mapsto h(x)-sx$ is not injective by the
definition of $D$, and hence it is not surjective.
Choose $c\in\F_p$ outside its image. Then $(-s,1,-c)$ belongs
to $K_s$, to no other $K_{s'}$, and to no $H_x$.
This proves minimality.

Finally, membership in both $K_1$ and $K_{-1}$ forces
$u=v=0$, and then membership in $H_0$ forces $w=0$.
So the intersection of all the displayed subgroups is
$\{0\}$, and their number is $p+(p+3)/2=3(p+1)/2$.
\end{proof}

\begin{remark}
The construction in Theorem \ref{th-GS} is the dual form of
a classical R\'edei-type blocking set in the projective plane
$\mathrm{PG}(2,p)$: the graph of $h(x)=x^{(p+1)/2}$ together
with its determined directions on the line at infinity
(see Blokhuis and Brouwer \cite[Example 1]{BB86}).
The proof above gives all the required group-covering
properties directly.
\end{remark}

For the cover of Theorem \ref{th-GS}, the index of the
intersection is $p^3$, whereas
$$k=\f{3(p+1)}2\ls2p-1=1+(3-1)(p-1)$$
for every $p\gs5$, contrary to \eqref{GS}.
All subgroups of $G$ are normal. Moreover, for any $m\in\Z^+$
we can add $m-1$ copies of $G$ to this cover. The resulting
$m$-cover remains minimal, because the original cover has a
point belonging only to each given member; in particular it
has a point of multiplicity exactly one. Its intersection is
unchanged, and $k$ and the right-hand side of \eqref{GS} both
increase by $m-1$. Thus there are counterexamples for every
positive integer $m$.

\subsection{An analogue of Zhang's theorem}

In 1989 M. Z. Zhang \cite{Z89} proved that for any finite
cover $\{a_i+n_i\Z\}_{i=1}^k$ of $\Z$ by residue classes,
there is a nonempty $I\se\{1,\ldots,k\}$ with
$\sum_{i\in I}1/n_i\in\Z^+$.
For stronger results on such sums see \cite[Theorem 2]{S95}
and \cite[Theorem I(i)]{S96}. In \cite[Problem 3, p.~4318]{S96}
the author proposed extending several results on covers of
$\Z$ to covers of groups by cosets of subnormal subgroups.
In particular, this entails the following assertion:
if $\{a_iG_i\}_{i=1}^k$ covers $G$ with all $G_i$ subnormal
in $G$ and of finite index, then
\begin{equation}\label{Zhang}
\sum_{i\in I}\f1{[G:G_i]}\in\Z^+
\quad\text{for some }\emptyset\ne I\se\{1,\ldots,k\}.
\end{equation}
This is a special case of the proposed extension of
Theorem I(i) in \cite{S96}, obtained by taking $m=1$ and all the positive integer weights
equal to one.
We disprove this assertion by constructing an infinite
family of minimal covers of finite abelian groups.

\begin{theorem}\label{th-Zhang}
For every odd prime $p$, the group $C_2^2\times C_p^2$
admits a minimal $1$-cover consisting of $2p-1$ cosets
of index $4p$ and $p^2+p-1$ cosets of index $2p^2$,
such that no nonempty subsystem satisfies \eqref{Zhang}.
Here $C_n$ denotes a cyclic group of order $n$.
\end{theorem}

\begin{proof}
Write $V=C_2^2=\{a,b,c,d\}$ with four distinct elements
$a,b,c,d$, and use the additive group $G=V\times\F_p^2$.
First take the following $2p-1$ cosets of order-$p$ subgroups:
\begin{align*}
A_t&=\{a\}\times\{(t,v):\ v\in\F_p\}
\quad(t\in\F_p^\times),\\
B&=\{b\}\times\{(u,0):\ u\in\F_p\},\\
D_s&=\{d\}\times\{(u,su):\ u\in\F_p\}
\quad(s\in\F_p^\times).
\end{align*}
Indeed, the second coordinates in these products are affine
lines over $\F_p$, and the first coordinates are singletons.
For each $y=(u,v)\in\F_p^2$ add the following cosets of
order-two subgroups:
\begin{equation*}
\begin{array}{c|l}
\text{Condition on }(u,v)&\text{Cosets added}\\ \hline
u\ne0,\ v=0 & \{c,d\}\times\{y\}\\
u\ne0,\ v\ne0 & \{b,c\}\times\{y\}\\
u=v=0 & \{a,c\}\times\{y\}\\
u=0,\ v\ne0 & \{a,b\}\times\{y\},\ \{c,d\}\times\{y\}
\end{array}
\end{equation*}
These are indeed cosets, since in $V$ any two distinct
elements form a coset of a subgroup of order two.
The number of cosets added is
$$ (p-1)+(p-1)^2+1+2(p-1)=p^2+p-1.$$

For $y=(u,v)$, the points in the fiber $V\times\{y\}$
covered by the initial $2p-1$ cosets have first coordinates
as follows:
\begin{equation*}
\begin{array}{c|c}
\text{Condition on }(u,v)&\text{First coordinates covered}\\ \hline
u\ne0,\ v=0 & a,b\\
u\ne0,\ v\ne0 & a,d\\
u=v=0 & b,d\\
u=0,\ v\ne0 & \emptyset
\end{array}
\end{equation*}
For instance, when $uv\ne0$ the only initial cosets meeting
the fiber are $A_u$ and $D_{v/u}$.
All remaining points in each fiber are covered exactly once
by the added cosets. Among the initial cosets the only
overlap occurs at $(d,0,0)$, where the multiplicity is $p-1$.
Every coset has a point covered by it alone (for each $D_s$
use a point with $u\ne0$). Hence the whole system is a minimal
$1$-cover of $G$.

Since $|G|=4p^2$, the sum of the reciprocals of all subgroup
indices in the cover equals
\begin{equation}\label{total}
\f{2p-1}{4p}+\f{p^2+p-1}{2p^2}
=1+\f{p-2}{4p^2}<2.
\end{equation}
If a nonempty subsystem had a positive integral sum of
reciprocals of indices, that sum would have to be $1$ by
\eqref{total}. Then the sum of the cardinalities of the
cosets omitted from the subsystem would be
$$4p^2\l(1+\f{p-2}{4p^2}-1\r)=p-2.$$
Every coset has cardinality $2$ or $p$.
Since $0<p-2<p$, all the omitted cosets would have
cardinality $2$, which cannot give the odd sum $p-2$.
This contradiction completes the proof.
\end{proof}

\begin{remark}
For $p=3$, Theorem \ref{th-Zhang} gives a cover of
$C_6\times C_6$ consisting of five cosets of index $12$
and eleven cosets of index $18$; the sum of the reciprocals
of the indices is $37/36$.
All the subgroups in Theorem \ref{th-Zhang} are normal.
Thus abelianity, even together with minimality of the cover,
does not suffice to extend Zhang's theorem.
For an exact $m$-cover of a finite group, by contrast,
the sum over the entire system is $m$ simply by counting.
\end{remark}

\subsection{The conjecture on pairwise disjoint cosets}

Conjecture 1.2 of \cite{S06}, posed in 2004, states that
for any $k>1$ pairwise disjoint left cosets
$a_1G_1,\ldots,a_kG_k$ of finite-index subgroups of a group $G$,
there exist $1\ls i<j\ls k$ with
\begin{equation}\label{gcdconj}
\gcd([G:G_i],[G:G_j])\gs k.
\end{equation}
This was motivated by the author's solutions \cite{ChinAnn} to two problems of Huhn and Megyesi
\cite{HM} on disjoint residue classes. The cases $k=3,4$ were established by W.-J. Zhu \cite{Zhu}
(the case $k=2$ was already noted in \cite[Remark 2.2]{S06}).
A proof for $k=5$ was given by Zhu Gong in her 2010 Bachelor's thesis at Nanjing University 
supervised by the author.

Recently, Ke Xiang \cite{Ke26} exhibited a finite counterexample
in the group $A_5\times C_3\times S_3\times C_2\times C_6$
of order $12960$, where $A_5$ is the alternating group on five
letters and $S_3$ the symmetric group on three letters.
The construction, given with an explicit finite certificate,
consists of $2159$ cosets of size $6$, one of size $3$
and one of size $2$, all pairwise disjoint. In other words,
the $2161$ subgroup indices are $2160$ (with multiplicity
$2159$), $4320$ and $6480$. For every pair the gcd is
$2160<2161$, contradicting \eqref{gcdconj}.
The construction leaves just one element of the group
uncovered, since $6\cdot2159+3+2=12959$.
We refer the reader to \cite{Ke26} for the coset construction
and its certificate.

On 22 December 2026, M. Pozzi \cite{Pozzi26} gave a
counterexample even in a solvable group, namely
$(S_4\times C_3)\times(S_3\times C_2)$ of order $864$.
There are $145$ pairwise disjoint cosets in his construction:
$143$ of size six, one of size three and one of size two.
Thus the indices are $144$ (with multiplicity $143$), $288$ and
$432$, and all the pairwise gcds are $144$. This leaves just
one element uncovered. Both counterexamples use subgroups
that are not subnormal.

In view of these counterexamples, we propose the following
version of \cite[Conjecture 1.2]{S06}.

\begin{conjecture}\label{subnormal-gcd}
Let $a_1G_1,\ldots,a_kG_k$ ($k>1$) be pairwise disjoint left
cosets in a group $G$, where each $G_i$ is a finite-index
subnormal subgroup of $G$. Then there exist $1\ls i<j\ls k$
such that
$$\gcd([G:G_i],[G:G_j])\gs k.$$
\end{conjecture}

By passing to the quotient by the intersection of the cores
$(G_i)_G$, which is a finite-index normal subgroup of $G$,
one may reduce Conjecture \ref{subnormal-gcd} to finite groups.
Since each given coset is a union of cosets of this normal
subgroup, disjointness is preserved; subnormality and all the
indices are also preserved.

The following partial result is useful in this connection.

\begin{theorem}\label{th-disjoint}
Let $a_1G_1,\ldots,a_kG_k$ ($k>1$) be pairwise disjoint
left cosets of finite-index subnormal subgroups of a solvable
group $G$. Write $n_i=[G:G_i]$ and put
$$D=\lcm_{1\ls i<j\ls k}\gcd(n_i,n_j).$$
Then $k\ls D$.
\end{theorem}

\begin{proof}
Passing to the finite quotient just described, we may assume
that $G$ is finite. Write $|G|=\prod_{t=1}^s p_t^{\al_t}$,
where the $p_t$ are distinct primes and $\al_t>0$. By
Hall's theorem for finite solvable groups, there is a chain
of subgroups
$$\{e\}=K_0<K_1<\cdots<K_s=G,$$
where $K_t$ has order $\prod_{h=1}^t p_h^{\al_h}$.
Indeed, the chain can be constructed downwards by applying
Hall's theorem within each successive subgroup.

Put $u_{it}=\ord_{p_t}(n_i)$ and $b_t=\ord_{p_t}(D)$.
For each $t$, at most one index $i$ has $u_{it}>b_t$,
since $b_t=\max_{i<j}\min(u_{it},u_{jt})$.
The intersection of a Hall $\pi$-subgroup of a finite group
with a subnormal subgroup is a Hall $\pi$-subgroup of the latter,
where a Hall $\pi$-subgroup has order divisible only by primes
in $\pi$ and index divisible only by primes outside $\pi$.
For a normal subgroup $H$ and a Hall $\pi$-subgroup $K$ this
follows from $[H:H\cap K]=[HK:K]\mid [G:K]$; the subnormal
case follows by induction along a subnormal chain. Hence
$$[G_i\cap K_t:G_i\cap K_{t-1}]=p_t^{\al_t-u_{it}}.$$

We show by induction on $t$ that each left coset of $K_t$
meets at most $B_t=\prod_{h=1}^t p_h^{b_h}$ of the given
cosets, with $B_0=1$. This holds for $t=0$ by disjointness.
Suppose that $1\ls t\ls s$ and let $I$ be the set of indices
of the given cosets meeting a fixed coset $xK_t$.
For each $i\in I$, the intersection with $xK_t$ is
a translate of $G_i\cap K_t$, and it meets exactly
$[G_i\cap K_t:G_i\cap K_{t-1}]$ of the left $K_{t-1}$-cosets
in $xK_t$. Count these incidences using the induction hypothesis
and the fact that $[K_t:K_{t-1}]=p_t^{\al_t}$ to obtain
$$\sum_{i\in I}p_t^{\al_t-u_{it}}\ls p_t^{\al_t}B_{t-1},
\quad\text{i.e.,}\quad
\sum_{i\in I}p_t^{-u_{it}}\ls B_{t-1}.$$
If $I\ne\emptyset$, all but at most one of the summands are
at least $p_t^{-b_t}$, and every summand is positive. Thus
$$|I|-1<p_t^{b_t}B_{t-1}=B_t,$$
which gives $|I|\ls B_t$; the same inequality holds if $I$ is
empty. For $t=s$ we have $I=\{1,\ldots,k\}$ and $B_s=D$,
as required.
\end{proof}

\begin{remark}
Theorem \ref{th-disjoint} confirms Conjecture \ref{subnormal-gcd}
for solvable groups whenever one of the pairwise gcds is a
multiple of all the others, in particular when they are
all equal. In general, $D$ need not be one of the pairwise
gcds, so this theorem does not settle the conjecture.
\end{remark}

In fact, the particular index pattern in the two counterexamples above
is impossible for subnormal subgroups of any group, not just
solvable groups.

\begin{proposition}\label{prop-pattern}
Let $d\in\Z^+$ with $d>1$. A group cannot have $d+1$
pairwise disjoint left cosets of finite-index subnormal subgroups
whose indices are $d$ (with multiplicity $d-1$), $2d$ and $3d$.
\end{proposition}

\begin{proof}
By the same quotient reduction we may take $G$ finite.
Its order is divisible by $6d$; write $|G|=6dh$.
The cosets have sizes $6h$ (with multiplicity $d-1$),
$3h$ and $2h$, so their union leaves exactly $h$ elements
uncovered. Let $R$ be a Sylow $2$-subgroup of $G$ and put
$c=\ord_2(h)$. By subnormality, $G_i\cap R$ is
a Sylow $2$-subgroup of $G_i$, by the Hall intersection
property used above. Whenever a given coset $a_iG_i$ meets a
left coset $xR$, their intersection is a translate of
$G_i\cap R$. Its size is therefore $2^{c+1}$ except
for the coset of size $3h$, for which it is $2^c$.
The latter meets exactly $3h/2^c$ different left cosets of $R$.

In each of those left $R$-cosets the number of covered
elements is congruent to $2^c$ modulo $2^{c+1}$, by
disjointness and the intersection sizes just established.
Since $2^{c+1}\mid |R|$, each contains at least $2^c$
uncovered elements. In total at least $3h$ elements of
$G$ are uncovered, contradicting the fact that exactly $h$
are uncovered.
\end{proof}

Proposition \ref{prop-pattern}, with $d=2160$ and $144$,
respectively, explains why the index patterns of the
counterexamples of Ke Xiang and Pozzi cannot yield a
counterexample to Conjecture \ref{subnormal-gcd}.

The specialization of Conjecture \ref{subnormal-gcd} to $G=\Z$
is the problem of a large gcd among the moduli of pairwise
disjoint residue classes. For this specialization, K. O'Bryant \cite{Bry} confirmed the conjecture for $k\ls20$,
and J. Fornal and Y.-C. Sun
\cite{FS26} recently established, as $k\ra\infty$,
$$\max_{1\ls i<j\ls k}\gcd(n_i,n_j)
\gg k\exp\bigg(-(2+o(1))\sqrt{\f{\log k}{\log\log k}}\bigg),$$
where $n_1,\ldots,n_k$ are the moduli and $\gg$ denotes a
lower bound up to a positive absolute constant.

\medskip
\noindent{\bf AI disclosure.} We use AI in the preparation and final check of this manuscript.
The author is responsible for all the mathematical contents in this paper.

\end{document}